\documentclass[11pt,letterpaper,onecolumn]{article}
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.08in,headheight=14pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{164B5B}
\usepackage[colorlinks=true,allcolors=ink,bookmarksopen=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\lead}[1]{\textbf{#1.}\enspace}

\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb{P}}
\newcommand{\pos}[1]{(#1)_+}

\hypersetup{pdftitle={Four Results on Representing and Recovering the Structure of Subset Sums},pdfauthor={Dimche Kostadinov},pdfkeywords={Subset Sum, CNF encodings, knowledge compilation, DNNF, threshold functions, tensor trains, roots of unity}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{bracehtipdownleft}{23DF}
\pdfglyphtounicode{bracehtipdownright}{200B}
\pdfglyphtounicode{bracehtipupleft}{200B}
\pdfglyphtounicode{bracehtipupright}{200B}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\newcommand{\yes}{\mathcal{Y}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cH}{H_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\lmax}{\ell_*}
\newcommand{\side}{\operatorname{sgn}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Four Results on Representing and\\[3pt] Recovering the Structure of Subset Sums\par}
\vspace{7pt}
{\large Reusable encodings, compiled circuits, exchange classes, and exact recovery\par}
\vspace{11pt}
{\large Dimche Kostadinov}\footnote{Independent researcher, Zurich, Switzerland. This work was done in a private capacity. Appendix~\ref{app:status} states what has been checked, by whom and how, and describes the use of AI tools.}\\[3pt]
{\small December 2026}
\end{center}
\vspace{4pt}

\begin{abstract}
\noindent A list of \(n\) integers determines a great deal: the set of all subset sums, the subsets that reach a given target, the subsets that stay below it. How large must a description of this information be, and how much of it can a small description retain? This paper collects four results on such descriptions. The first two concern random lists, the third an explicit family, and the fourth a related problem of exact recovery.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item[\textbf{I.}] \emph{One formula for all targets.} For \(n\) random \(n\)-bit weights, a width-\(k\) CNF with auxiliary variables that accepts exactly the attainable targets needs \(\Omega_k(n^{1+1/k}/\log n)\) variables with high probability, with any number of clauses. With linearly many clauses the answer is \(\Theta(n^2/\log n)\) at width three.
\item[\textbf{II.}] \emph{Equality against comparison.} For random \(b\)-bit weights with \(b\) proportional to \(n\) and the midpoint target, the logarithm of the size of a decomposable circuit is \(\min(b,(n-b)_+)\) for the test ``the sum equals the target'' and \(\min(b,n/2)\) for ``the sum is at most the target'', up to \(O(\sqrt n)\). Comparison stays hard where equality becomes trivial.
\item[\textbf{III.}] \emph{What symmetry does not show.} For each \(h\) there are \(4h+2\) odd weights whose threshold function at the midpoint has only two classes of interchangeable items, while all subset sums are distinct and contain no three-term arithmetic progression, and every test that fixes at most \(h\) coordinates is passed.
\item[\textbf{IV.}] \emph{Exact recovery from roots of unity.} An integer vector of length \(2^m\) whose low-bit unfoldings have rank at most \(r\) can be reconstructed exactly, as a rational tensor train, from at most \(4mr^2\) evaluations of its polynomial at primitive \(2^{m+1}\)-st roots of unity in prime fields.
\end{enumerate}
The parts can be read independently. Section~\ref{sec:guide} is a reading guide and explains how they relate. Appendix~\ref{app:status} states exactly what has been checked by computation and in the Lean proof assistant, and what has not.
\end{abstract}

\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}

\clearpage
\section{Overview and reading guide}\label{sec:guide}

\subsection{The common question}
Let \(w=(w_1,\ldots,w_n)\) be a list of integers and write \(s(x)=\sum_iw_ix_i\) for \(x\in\{0,1\}^n\). Deciding whether \(s(x)=T\) has a solution is \textsc{Subset Sum}. This paper does not study how fast that question can be answered. It studies \emph{descriptions}: objects of a restricted form that are computed once from the list and must then carry certain information about all the sums. Three kinds of description appear.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item A \emph{formula in the target}. Its inputs are the binary digits of \(T\), and it must accept exactly the attainable targets. This is the natural object if the list is fixed and many targets are queried.
\item A \emph{circuit in the selection}. Its inputs are the bits \(x_i\), and it computes whether \(s(x)=T\), or whether \(s(x)\le T\), for one fixed target. This is the object studied in knowledge compilation.
\item A \emph{partition of the items} into classes that can be exchanged without changing the side of the target on which any subset lies. This is the description by symmetry.
\end{itemize}
Parts~I--III take these in turn. In each case the result says how much the restricted description must contain, or how little it reveals. Part~IV is of a different kind. It concerns an integer vector that is seen only through values of its generating polynomial at roots of unity, and shows that low-rank structure allows exact recovery from few such values. It arose in the same research programme and uses none of the other parts; it is included here as the constructive counterpart to three results about limits.

Two companion papers treat proof complexity for the same equation~\cite{K1,K2}, and a third treats algorithms~\cite{K5}.

\subsection{The four results at a glance}

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.75cm}p{3.7cm}p{3.1cm}p{6.3cm}@{}}
\toprule
Part & Description & Input & Result\\
\midrule
I & Width-\(k\) CNF with hidden variables, in the digits of the target & \(n\) random \(n\)-bit weights & At least \(\Omega_k(n^{1+1/k}/\log n)\) variables; \(\Theta(n^2/\log n)\) with linearly many clauses at width three\\
II & Decomposable circuit (DNNF) or read-once branching program, in the selection bits & \(n\) random \(b\)-bit weights, midpoint target & Log-size \(\min(b,(n-b)_+)\) for equality and \(\min(b,n/2)\) for comparison, up to \(O(\sqrt n)\)\\
III & Exchange classes of the threshold function & An explicit family of \(4h+2\) odd weights & Two classes, yet distinct sums, no three-term progressions, and all tests on \(h\) coordinates passed\\
IV & Rational tensor train of width \(r\) & Evaluations at primitive roots in prime fields & Exact recovery from at most \(4mr^2\) evaluations, with probability \(1-\delta\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw=ink,rounded corners=3pt,align=center,inner sep=5pt,text width=4.3cm,fill=ink!5},
  mid/.style={draw=black!60,rounded corners=3pt,align=center,inner sep=6pt,text width=3.4cm,fill=black!4},
  arr/.style={->,black!60}]
\node[mid] (m) at (0,0) {\textbf{A list of integers}\\ and all its subset sums};
\node[box] (a) at (-5.3,1.75) {\textbf{Part I}\\ a formula in the target:\\ how many variables?};
\node[box] (b) at (5.3,1.75) {\textbf{Part II}\\ a circuit in the selection:\\ equality or comparison?};
\node[box] (c) at (5.3,-1.75) {\textbf{Part III}\\ classes of equal items:\\ what do they hide?};
\node[box] (d) at (-5.3,-1.75) {\textbf{Part IV}\\ values at roots of unity:\\ exact recovery};
\draw[arr] (m) -- (a); \draw[arr] (m) -- (b); \draw[arr] (m) -- (c); \draw[arr,dashed] (m) -- (d);
\end{tikzpicture}
\caption{Three descriptions of the subset sums of a list, and a recovery problem. No part depends on another.}
\label{fig:map}
\end{figure}

\subsection{The ideas, in the order in which they appear}

\lead{Count what one short description can cover (Part I)} A formula with hidden variables is hard to reason about, because the hidden variables need not mean anything. Part~I avoids them. It uses only the set of targets that the formula accepts. The main lemma shows that, for random weights, a description of few bits can be \emph{sound} (accept only attainable targets) on only a small set. A formula with many clauses is first split, by the sparsification lemma, into many formulas with few clauses each; every piece is a short sound description, and there are too few pieces to cover all attainable targets. A matching construction with linearly many clauses shows that the bound \(n^2/\log n\) is the truth in that regime.

\lead{Count a band below the threshold (Part II)} For a circuit that reads the selection bits, the right measure is the number of different residual functions that remain after some of the bits are fixed. Part~II determines this number for equality and for comparison, at every cut, for random weights of any bit length. The two answers differ. When the weights are long, equality is almost surely never satisfied and its residuals collapse, while comparison still has about \(2^{n/2}\) of them. The proof therefore cannot count solutions. It counts the assignments in a narrow band just below the target and shows that no product set accepted by the comparison can contain many of them.

\lead{Symmetry is a weak witness (Part III)} If many items can be exchanged, the threshold function is simple in one sense: its value depends only on how many items are chosen from each class. Part~III characterizes the coarsest such partition and then shows how little it says about the numbers. In an explicit family there are only two classes. Nevertheless all \(2^n\) sums are different, no three of them form an arithmetic progression, and no assignment of a few coordinates can be excluded by the range test or by congruences.

\lead{Structure can also be exploited (Part IV)} Suppose a vector of \(2^m\) integers has low rank whenever it is unfolded along its low bits. Such a vector is a tensor train of small width. Part~IV recovers it exactly from few values of its polynomial at primitive roots of unity of order \(2^{m+1}\), taken in prime fields. Two short orbits of Galois conjugates identify a basis of rows in characteristic zero. A finite list of determinants then guarantees that the same choices are made after reduction modulo a random prime, and a rational lifting step returns exact fractions.

\subsection{How to read this paper}
Each part begins with a box that states its result in a few sentences, and then its own introduction. Each part fixes its own notation; the numbering of sections, theorems and equations runs through the whole paper.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Part~I is short. Its central lemma is elementary and its use of sparsification is by citation.
\item Part~II has two independent proofs of its width estimates: one through a local limit theorem, and one, valid for every bit length, through a finite energy recursion.
\item Part~III is the shortest and needs no background.
\item Part~IV is the longest and is algebraic. Readers interested only in \textsc{Subset Sum} can omit it.
\end{itemize}
The last paragraphs of each part state what the accompanying Lean development proves about it. Appendix~\ref{app:checks} lists the computations, and Appendix~\ref{app:status} gives the verification status of the whole paper.

\subsection{What is not claimed}
None of these results bounds the running time of an algorithm for \textsc{Subset Sum}. Parts~I and~II are statements about random weights, with high probability; they are not worst-case bounds, and Part~I restricts the width of the formula. In Part~I the lower bound for unrestricted clauses and the upper bound do not meet: the optimal number of variables at width three is open. In Part~II the error term \(O(\sqrt n)\) is in the exponent, and the explicit constants in the finite estimates are large. Part~III is a statement about one family and about the tests named there; it gives no lower bound for finding the classes. Part~IV assumes exact evaluations in fields chosen by the procedure, a known bound on the coefficients and a known bound on the rank; it does not treat approximate complex samples, and its constants are existence constants. The results have not been refereed. No claim of priority is made beyond what each part states about related work.

\clearpage
\part{One Formula for All Targets}\label{part:cnf}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part I in brief.} A fixed list of integers defines a Boolean function of the target bits. How many variables does a bounded-width CNF need to represent this function by existential projection? For $n$ independent uniform $n$-bit weights and each fixed $k\ge3$, we prove a lower bound of $\Omega_k(n^{1+1/k}/\log n)$ variables with high probability, allowing any number of clauses. With a linear clause budget, the order is $\Theta(n^2/\log n)$ already at width three. Both lower bounds hold on a short initial interval of targets. The proof bounds how many attainable targets a single short, sound description can cover. This permits a union over the projected leaves of a sparsification tree even when the hidden variables have no prescribed meaning.}}
\bigskip

\section{One formula for a family of queries}\label{C:sec1}
Once the weights are fixed, preprocessing can use the entire list. The interface to a query is much smaller. It consists of the digits of a single integer $t$. We ask for a Boolean formula with those input digits and arbitrary additional variables. The formula is chosen once, after seeing the list. Only the values of the input digits change between queries.

For example, the weights $(2,3,7)$ give the set $\{0,2,3,5,7,9,10,12\}$. A formula may give the same auxiliary assignment to the queries $3$ and $9$. Requiring that assignment to encode a subset would impose an extra restriction. Our lower bound uses only the set of accepted queries.

All logarithms are base two. Let $M=2^n$, $w_i\in\{0,\ldots,M-1\}$,
$\yes(w)=\{x^\top w:x\in\{0,1\}^n\}$, and
\[
 b=\lceil\log(nM+1)\rceil,\qquad D=\{0,\ldots,\lfloor nM/64\rfloor\}.
\]
A width-$k$ encoding on $N$ variables is a CNF with clauses of length at most $k$, the first $b$ variables designated as ordinary binary target bits, and
\[
 t\in\yes(w)\quad\Longleftrightarrow\quad
 \exists y\in\{0,1\}^{N-b}\ F_w(\operatorname{bin}_b(t),y)=1
 \qquad(t\in D).
\]
No requirement applies outside $D$. In particular, encodings correct on the full range satisfy this definition.

The order of choices matters. After seeing $w$, choose one formula $F_w$. It must then work for every $t\in D$. The witness $y$ may depend on $t$. For a negative answer, every $y$ must fail. A different formula chosen afresh for each target would be a different model.

\begin{theorem}\label{C:thm:main}
Let $w_i$ be independent and uniform in $\{0,\ldots,M-1\}$. Fix $k\ge3$. With probability tending to one as $n$ grows, every width-$k$ encoding satisfies
\[
 N=\Omega_k\left(\frac{n^{1+1/k}}{\log n}\right).
\]
For each fixed $d$, the additional condition of at most $dN$ clauses gives
$N=\Omega_{k,d}(n^2/\log n)$. Conversely, every list admits a width-three encoding on $O(n^2/\log n)$ variables with linearly many clauses. In the construction the number of auxiliary extensions equals the number of labelled subsets with the given sum.
\end{theorem}

These quantifiers matter. With $k=3$ and unlimited clauses the exponent in the first lower bound is $4/3$. With a fixed linear clause budget the exponent is $2$. The matching upper bound uses the latter regime. Thus the construction does not settle the optimal variable count for unrestricted width-three formulas.

\lead{Relation to earlier bounds}
Existential encodings can compress a Boolean function dramatically. Emdin, Kulikov, Mihajlin and Slezkin~\cite{parity} bound width and clause count for parity with auxiliary variables. Here the function varies with a random list, and we charge the entire variable pool. Krapivin, Przybocki and Subercaseaux~\cite{kps} study clause complexity, including encodings of $k$-CNF functions that allow unbounded output width. Our dense bound fixes output width and allows unlimited clauses. The sparsification lemma of Impagliazzo, Paturi and Zane~\cite{ipz} and the quantitative analysis of Calabro~\cite{cal} supply a cover by sparse formulas. The key issue is how to rule out a cover whose different members may use mutually unrelated witnesses for the same target.

\section{Short descriptions of sound sets}\label{C:sec2}
The next lemma uses two fields separately. Independence of masks is over $\mathbb R$. The space of functions can be over any one fixed field. Write $\yes_X(w)=\{x^\top w:x\in X\}$ for $X\subseteq\{0,1\}^n$.

\begin{lemma}\label{C:lem:trees}
Fix $X$, a finite integer domain $D$, and a decoder assigning to each binary string of length at most $B$ a space of functions on $D$ of dimension at most $R$. Draw the $w_i$ independently and uniformly from an interval of $M$ consecutive integers. For $1\le j\le n$, the probability that some described space contains a function $f$ with
\[
 \supp f\subseteq \yes_X(w)\cap D,\qquad |\supp f|>2^{j-1}
\]
is at most $2^{B+1}(R|X|/M)^j$. The coefficients selecting $f$ inside the space can depend on the draw.
\end{lemma}
\begin{proof}
Fix one space. A node at depth $i$ records independent masks $x_1,\ldots,x_i$ and target values $t_1,\ldots,t_i$ for their dot products. On $U=\operatorname{span}_{\mathbb R}\{x_1,\ldots,x_i\}$ these records determine a linear functional. Remove from $D$ the values predicted for all elements of $X\cap U$. At most $2^i$ values disappear. Indeed an invertible $i$-column minor gives an injective projection of $U$ onto $i$ coordinates, with at most $2^i$ Boolean images. At the root the only possible removal is zero.

Restrict the space to the remaining targets. Select a basis of evaluation functionals on this restriction, breaking ties by a fixed order on $D$. At most $R$ targets suffice since evaluation on the whole remaining domain is injective. At a node consistent with the draw, for $i<j$ a function as in the lemma survives the removal. At least one selected evaluation is nonzero. Soundness gives a mask realizing that target. The mask lies outside $U$, since its target survived.

Extend the record by branching over these targets and masks outside $U$. The tree depends on the fixed description and the records alone. A successful draw follows a length-$j$ path. Each of at most $(R|X|)^j$ paths gives $j$ independent linear equations. Exposing all coordinates except $j$ pivot coordinates leaves at most one possible tuple of pivot weights. Thus a fixed path has probability at most $M^{-j}$. Union over paths and fewer than $2^{B+1}$ descriptions proves the bound.
\end{proof}

\section{Many small attainable targets}\label{C:sec3}
The choice of $D$ makes the admissible mask family small enough for the probability estimate, while retaining many attainable targets. Let
\[
 X=\{x:|x|\le\lfloor n/3\rfloor\},\qquad
 B=\lfloor n^2/2048\rfloor,\quad j=\lceil n/32\rceil .
\]
\begin{lemma}\label{C:lem:cover}
For any decoder fixed before the draw, with $R\le2^{n/32}$, with high probability at least $2^{n/16-6}$ sound supports are needed to cover $\yes(w)\cap D$.
\end{lemma}
\begin{proof}
For $n\ge3$ the number of weights below $M/8$ has mean $n/8$. A Chernoff bound puts it below or equal to $3n/16$ except with exponentially small probability. At most $n/8$ other items fit into a target in $D$. Thus every witness in $D$ has size at most $5n/16<n/3$. In particular $\yes_X(w)\cap D=\yes(w)\cap D$. With $\cH$ the binary entropy function, $|X|\le 2^{n\cH(1/3)}\le 2^{15n/16}$. One obtains the first inequality by giving each such mask its probability under independent Bernoulli$(1/3)$ bits.

Take $a=\lfloor n/64\rfloor$. All $a$-element masks have sums in $D$. Distinct masks collide with probability at most $1/M$, by exposing all but one differing coordinate. A union bound costs at most $\binom{n}{a}^2/M=2^{-\Omega(n)}$ since $2\cH(1/64)<1$. Hence at least $\binom{n}{a}\ge(n/a)^a\ge2^{3n/32-6}$ distinct targets occur for large $n$.

Apply Lemma~\ref{C:lem:trees} to the original independent draw. Its logarithmic bound is at most $B+1-nj/32\le 1-n^2/2048$. Intersect the three events by a union bound. Every sound support has at most $2^{j-1}\le2^{n/32}$ targets. Division gives the claim.
\end{proof}

\section{From sparse covers to a variable bound}\label{C:sec4}
\begin{proof}[Proof of the lower bounds in Theorem~\ref{C:thm:main}]
Use one fixed decoder for all clause lists, with self-delimiting headers specifying $N$ and the clause count. List signed variable indices and clause lengths. The decoder projects to the first $b$ variables, restricts to $D$ and takes the span of the indicator, so $R=1$. A width-$k$ formula of $dN$ clauses or fewer costs at most $C_{k,d}N\log(2N)$ bits. If $N\le c_{k,d} n^2/\log n$ for a sufficiently small constant, this gives one sound piece of at most $B$ bits, contradicting Lemma~\ref{C:lem:cover}.

Now remove the bound on the number of clauses. For $0<\epsilon\le1$, sparsification~\cite{ipz,cal} covers the satisfying assignments by at most $2^{\epsilon N}$ width-$k$ formulas on the same variables. For fixed $k$, each has at most
\[
 C_k N\big(\epsilon^{-1}\log(2/\epsilon)\big)^{k-1}
\]
clauses. The dependence on $\epsilon$ matters. In Calabro's proof~\cite[Lemma 5.14, (5.4), Theorem 5.15]{cal}, the frequency for $h=1$ is bounded by $2+4\alpha(32\alpha)^{k-2}$ with $\alpha=O_k(\epsilon^{-1}\log(2/\epsilon))$. Sum this bound over literals. An empty clause can be handled by the empty accepted set. The final, coarser frequency estimate alone would lose the claimed power.

Choose $\epsilon=n/(32N)$, which is admissible since $N\ge b\ge n$. Existential projection distributes over union, so every projected leaf is sound on $D$, and together they cover $\yes(w)\cap D$. The description per leaf has length at most
\[
 C'_k N (N/n)^{k-1}\log^{k-1}(64N/n)\log(2N).
\]
For $N\le c_k n^{1+1/k}/\log n$ and $0<c_k\le1$ this is at most $C''_k c_k^k n^2$ for large $n$. Choose $c_k$ small enough to fit $B$. The $2^{n/32}$ possible leaves fall short of $2^{n/16-6}$. The event used here holds simultaneously for every choice of leaf descriptions, including those selected after the weights were read.
\end{proof}

\lead{A limited dependence on the target}
Suppose a different clause list over a common variable pool is allowed for each $t$. For each active clause suppose that fixing at most $q$ target bits to their current values forces the clause to be active throughout $D$. Different clauses may use different bits, and a single clause may have several forcing patterns. For every forcing pattern $P$ and its clause $C$, include $\neg P\lor C$, where $P$ is the conjunction of those bit tests. If $C$ is active at $t$, at least one of its forcing patterns is true and its implication enforces $C$. If $C$ is inactive, every one of its forcing patterns is false. Hence the implications impose precisely the active list at each $t\in D$. The resulting fixed formula has width at most $k+q$. Thus for fixed $q$ the dense lower bound applies at that width, regardless of how many such patterns are used. Unrestricted dependence of the clause list on all bits falls outside the argument.

\section{A matching representation with linearly many clauses}\label{C:sec5}
\begin{proof}[Proof of the upper bound in Theorem~\ref{C:thm:main}]
Use one free selection bit per item, shared by all columns. Split every weight into chunks of $a=\max(1,\lfloor(\log n)/2\rfloor)$ bits, padding at the high end. We bound the size of a bounded fan-in circuit for one column.
\begin{enumerate}
\item Group indices with equal chunk value $v$ and count their selected bits, obtaining $c_v$. A balanced tree on $s$ bits, padded to a power of two, uses $O(s)$ gates since level $j$ costs $O(sj/2^j)$. Summed over nonempty groups the cost is $O(n)$.
\item Multiply each $c_v$ by the constant $v$ by shifts and additions. There are at most $\sqrt n$ constants for large $n$. The products and their sum fit in $a+\lceil\log(n+1)\rceil$ bits, so $O(\sqrt n\log^2 n)$ gates suffice.
\item Shift the column total to its place and accumulate at width $b$, using $O(n)$ gates per column. Nonnegativity bounds each partial value by the full sum, which is less than $nM$.
\end{enumerate}
There are $O(n/\log n)$ columns. Compare the result to the target with $O(n)$ further gates. For a two-input gate, forbid its four incorrect input-output triples by width-three clauses. Fix constant wires and assert the final comparison. Every selection determines exactly one consistent internal assignment, by induction in circuit order. It extends to a satisfying assignment precisely at the indicated sum. The variable and clause bounds follow.
\end{proof}

\lead{What Lean proves about Part I}
The Lean theorem \texttt{Scope18.paper12} gives a vanishing probability of an encoding below $n^{4/3}/(10^6\log n)$ at width three. Its second conjunct gives the analogous bound $n^2/(32768(k+1)(d+1)\log n)$ for at most $dN$ clauses. Both use the stated initial interval. The lemma \texttt{guarded} in \texttt{FiveLocal.lean} verifies the guarded-clause equivalence pointwise for every witness on the specified domain. The width accounting, dense widths above three and the matching construction use written arguments. The results do not bound single-query running time.

\clearpage
\part{Equality and Comparison at a Random Midpoint}\label{part:widths}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part II in brief.} We compare two Boolean functions on subsets of the same random list. One tests whether a sum equals the rounded midpoint. The other tests whether it is at most that midpoint. For independent weights uniform on $\{1,\ldots,2^b\}$ we determine both logarithmic residual widths to within $O(\sqrt n)$ simultaneously at every cut, for every sequence of nonnegative integers $b=b(n)$. For $b=\Theta(n)$ the logarithms of the minimum decomposable circuit sizes are $\min(b,(n-b)_+)$ for equality and $\min(b,n/2)$ for comparison, to the same accuracy. The distinction persists when equality is almost surely empty. A local limit argument controls the relevant band counts. A separate proof of the two binary width estimates uses a uniform random shift and a rounding argument.}}
\bigskip

\section{Two predicates on one sample}\label{W:sec1}
Let $w_1,\ldots,w_n$ be independent uniform integers in $\{1,\ldots,M\}$ with $M=2^b$, $b=\Theta(n)$ integral. Write $W=\sum_i w_i$, $T=\lfloor W/2\rfloor$ and $s(x)=\sum_i w_ix_i$. We study
\[
 f_{=}(x)=[s(x)=T],\qquad f_{\le}(x)=[s(x)\le T].
\]
The weights are fixed when representing a function on all $2^n$ inputs. Its input is the selection vector $x$. For a set $A$ of $k$ indices let $w_f(A)$ be the number of distinct Boolean functions on $\bar A$ obtained by fixing all bits of $A$. We call these functions residuals. Put $u_+=\max(u,0)$. Logarithms are base two.

For example, let $w=(1,2,4)$, $T=3$ and fix the first two coordinates. The four partial sums are $0,1,2,3$. For equality the first three all induce the constant-zero function on the last bit. The fourth induces the function $[x_3=0]$. For comparison every partial sum induces $[x_3=0]$. Thus this cut has two equality residuals and one comparison residual. The theorem concerns the joint behavior of such counts on a single random list as $n$ grows.

\begin{theorem}\label{W:thm:cut}
With probability tending to one, simultaneously for all $A$,
\begin{align*}
 \log w_{f_=}(A)&=\min\{k,n-k,b,(n-b)_+\}+O(\sqrt n),\\
 \log w_{f_{\le}}(A)&=\min\{k,n-k,b\}+O(\sqrt n).
\end{align*}
The second estimate holds also for the three-valued sign of $s(x)-T$.
\end{theorem}

\begin{theorem}\label{W:thm:dnnf}
Let $S$ denote minimum DNNF size measured in gates plus wires, or minimum size of a deterministic syntactic read-once branching program. With high probability,
\[
 \log S(f_=)=\min\{b,(n-b)_+\}+O(\sqrt n),\qquad
 \log S(f_{\le})=\min\{b,n/2\}+O(\sqrt n).
\]
\end{theorem}

For instance, take $n=4u$ and $b=3u$. Every balanced cut has about $u$ bits of residual information for equality and $2u$ bits for comparison, up to $O(\sqrt u)$. At $b=n$, equality is usually constant but comparison retains the full leading exponent $n/2$. This last distinction motivates counting a band of assignments just below the threshold. A proof using only assignments at equality would lose all leverage there.

\lead{Background}
Borgs, Chayes and Pittel~\cite{bcp} locate the perfect-partition transition for the same random integer model. Existence is one aspect of the problem. Our question concerns the size of a representation of the whole predicate. Hosaka et al.~\cite{hosaka} studied worst-case OBDD size for threshold functions with fixed or chosen variable order. De Colnet~\cite{dc} used rectangle covers and threshold models to prove an exponential lower bound for a family of pseudo-Boolean constraints in DNNF. Mengel and Vinall-Smeeth~\cite{mv} study deterministic DNNFs for database lineages. In our model OR branches may overlap, and the counting argument needs only a cover. We use a uniform interval estimate for the random list and keep both children of a gate and its external variables as three separate factors. This gives the same leading rate for arbitrary decompositions and ordered diagrams.

\section{Residuals and a deterministic product bound}\label{W:sec2}
Let $P,Q$ be the sets of possible sums on $A,\bar A$, respectively. For $p\in P$ set $d=T-p$. An equality residual is nonempty precisely when $d\in Q$. Different nonempty residuals are disjoint, and all misses give the same residual. The comparison residual is determined by the number of distinct $q\in Q$ with $q\le d$. These counts distinguish the residuals, since each $q$ has a witness. For the three-valued predicate one needs the two counts for $q<d$ and $q\le d$, which differ by at most one.

There is also a direct comparison between the widths of the sign and the comparison rows. At any real threshold, for any weights and cut,
\begin{equation}\label{W:eq:tag}
           w_{\le}(A)\le w_{\rm sign}(A)\le 2w_{\le}(A).
\end{equation}
The sign row determines the comparison row. In the other direction, keep one further bit saying whether any suffix attains equality. If there is no such suffix, every accepted suffix is strictly below the target. Otherwise the equality suffixes are precisely the accepted suffixes of largest sum. This determines the full row, including ties. The factor two is attained even at the rounded midpoint. For weights $(1,2)$ and prefix the first bit, both comparison rows accept only the zero suffix at target $1$. Exactly one has an equality.

Consequently all three widths are at most $\min(2^k,2^{n-k+1}+1,nM+1)$. Equality also admits the bound one plus the number of hits. In any variable order the residuals form a layered ordered diagram. Equal residuals have equal restrictions after either value of the next bit. Thus the sum of the widths over the cuts of that order bounds the number of nodes.

For an integer $D\ge1$, define the band and the largest local concentration by
\[
 \mathcal N_D=\{x:T-D<s(x)\le T\},\qquad
 K(A,D)=\max_{a\in\mathbb Z}
 \#\{x_A:a-D<s_A(x_A)\le a\},
\]
where $s_A$ denotes the sum over $A$. The definition counts assignments with multiplicity.

\begin{lemma}\label{W:lem:prod}
Suppose a Cartesian product of local assignment sets on a partition $A_1,\ldots,A_t$ is contained in $f_{\le}^{-1}(1)$. Its intersection with $\mathcal N_D$ has at most $\prod_i K(A_i,D)$ elements.
\end{lemma}
\begin{proof}
For a nonempty product let $m_i$ be the largest local sum in factor $i$. The maxima can be attained together, so $\sum_i m_i\le T$. At a point in the band the nonnegative deficits $m_i-s_{A_i}$ sum to less than $D$. Each factor therefore lies within its own top $D$ integer levels at that point. Multiplication gives the bound. Empty products of model sets with an empty factor contribute zero.
\end{proof}

\section{An interval bound that permits adaptive cuts}\label{W:sec3}
\begin{lemma}\label{W:lem:uniform}
Let $a=\lceil 3\sqrt n\rceil$. With high probability, for all $A$ and all integers $1\le j\le\min(b,n)$, putting $D=M2^{-j}$,
\[
 K(A,D)\le 2^{\pos{|A|-j}+a}.
\]
\end{lemma}
\begin{proof}
Fix $A$, $k=|A|\le j$. When $a>k$ the bound is automatic. Count ordered tuples of $a$ linearly independent Boolean vectors in $k$ coordinates having all their sums in some common interval of $D$ integers. Subtracting the first row from each other row gives $a-1$ independent differences. After exposing all but $a-1$ pivot weights, each integer tuple of sum differences determines the remaining weights uniquely. Each difference has fewer than $2D$ possible values. The expected number of tuples is at most $2^{ka}(2D/M)^{a-1}$, already allowing the interval to depend on the draw.

If an interval contains more than $2^a$ assignments, at each step at most $2^{a-1}$ of them are in the previous span. Indeed a subspace of dimension $i$ projects injectively onto $i$ suitable coordinates and contains at most $2^i$ Boolean points. There are at least $2^{a(a-1)}$ tuples. Markov's inequality and the union bound over all $A$ of sizes at most $j$ give failure probability at most
\[
 2^{n+ja+(1-j)(a-1)-a(a-1)}\le 2^{2n+2a-a^2}.
\]
For larger $A$, fix all but $j$ of its bits in all possible ways and translate the interval. Sum the bounds for the $2^{k-j}$ restrictions. The failure estimate still tends to zero after the union over $j$.
\end{proof}

\section{The number of assignments just below the midpoint}\label{W:sec4}
\begin{lemma}\label{W:lem:mass}
Let $1\le j\le b$, $D=M2^{-j}$ and $\sigma^2=M^{-1}\sum_{i=1}^M i^2$. Then
\[
 \E|\mathcal N_D|=(1+o(1))\,2^n\frac{2D}{\sigma\sqrt{2\pi n}}.
\]
If $2^{n-j}/\sqrt n\to\infty$, then $|\mathcal N_D|/\E|\mathcal N_D|$ tends to one in probability.
\end{lemma}
\begin{proof}
Let $S_l$ be the sum of $l$ independent uniform draws from $\{\pm 1,\ldots,\pm M\}$. Uniformly for integer $|u|\le 2M$, as $l,M\to\infty$,
\begin{equation}\label{W:eq:local}
 \pr(S_l=u)=\frac{1+o(1)}{\sigma\sqrt{2\pi l}}.
\end{equation}
To see the uniformity, invert $\phi(t)^l$ on $[-\pi,\pi]$, where $\phi(t)=M^{-1}\sum_{i=1}^M\cos(it)$. For $|t|\le 1/M$, $\phi$ is positive and bounded by $\exp(-cM^2t^2)$ for an absolute $c>0$, using $1-\cos v\ge c'v^2$ on $[-1,1]$. With $t=y/(\sigma\sqrt l)$ Taylor expansion gives $\phi(t)=1-y^2/(2l)+O(y^4/l^2)$ for fixed $y$. The phase tends uniformly to one for the stated $u$, and Gaussian domination yields the main term. For $1\le M|t|\le 8$, uniform Riemann sums converge to $\sin(Mt)/(Mt)$ in the scaled variable. Its absolute value is bounded away from one there. This region contributes $O(\rho^l/M)$ for some $\rho<1$. Beyond $8/M$ geometric summation gives $|\phi(t)|\le\pi/(M|t|)$, whose $l$-th power integrates to $O((\pi/8)^l/M)$ for $l\ge2$. This proves~\eqref{W:eq:local}. Convolution also gives $\sup_u\pr(S_l=u)\le1/(2M)$ for $l\ge1$.

A random assignment independent of $w$ gives $2s(x)-W$ the law of $S_n$. For either parity of $W$, band membership is equivalent to $2s(x)-W\in I=\{-2D+1,\ldots,0\}$. This proves the expectation estimate.

For two independent assignments on the same draw, condition on the positions where their signs agree. Their discrepancies have the joint law $(U+V,U-V)$ for independent $U\sim S_l$, $V\sim S_{n-l}$, where the number $l$ of agreements is binomial with parameters $n,1/2$. Exactly $2D^2$ pairs in $I^2$ have equal parity. Each gives one integral inverse pair with both absolute values at most $2M$. For $|l-n/2|\le n^{2/3}$, the conditional joint probability is
\[
 (1+o(1))\frac{2D^2}{2\pi\sigma^2\sqrt{l(n-l)}}
   =(1+o(1))\left(\frac{2D}{\sigma\sqrt{2\pi n}}\right)^2.
\]
The atypical cases with $0<l<n$ contribute $O(D^2/M^2)\exp(-\Omega(n^{1/3}))$ by the convolution bound and a binomial tail bound. At $l=0,n$ the contribution is at most $2^{1-n}\pr(S_n\in I)$, negligible relative to $\pr(S_n\in I)^2$ under the growth hypothesis. This bounds the second moment of $|\mathcal N_D|/2^n$ and proves the assertion by Chebyshev's inequality.
\end{proof}

\section{From band counts to width and size}\label{W:sec5}
\begin{proof}[Proof of Theorem~\ref{W:thm:cut}]
For each residual, group the prefixes inducing it with all suffixes it accepts. This gives a cover of all accepted assignments by at most $w_f(A)$ products on $A,\bar A$. For comparison take $j=\min(b,\lfloor n/2\rfloor)$, so Lemma~\ref{W:lem:mass} gives at least $2^{n-j-O(\log n)}$ assignments in the band with high probability. Lemmas~\ref{W:lem:prod} and~\ref{W:lem:uniform} bound the contribution of a product by $2^{(k-j)_++(n-k-j)_++2a}$. Division uses the identity
\[
 n-j-(k-j)_+-(n-k-j)_+=\min\{k,n-k,j,n-j\}.
\]
Equation~\eqref{W:eq:tag} gives the same leading exponent for sign rows. For equality take $j=b$ when $b\le n-\sqrt n$. Then $D=1$ and the same proof applies. For larger $b$ the claimed lower estimate is already implied by width at least one.

The elementary bounds in Section~\ref{W:sec2} give all upper estimates except the hit-count term. Apply the expectation in Lemma~\ref{W:lem:mass} with $D=1$ and Markov's inequality. With high probability the number of hits plus one is at most $2^{(n-b)_++O(\log n)}$. At $b=n$ the expected number of hits is $O(n^{-1/2})$. All events used here are common to the cuts.
\end{proof}

\lead{Why three factors are useful}
A DNNF has literals and constants at its inputs and uses OR gates and AND gates with disjoint child variable sets. A two-part cover with one side between a third and two thirds of the inputs can lose a linear term in the exponent. Keeping the two children of a stopping gate separate avoids this loss.

\begin{lemma}\label{W:lem:three}
For $n\ge2$ a binary DNNF with $G$ gates has a model cover by at most $3G+1$ Cartesian products. Each product has three parts of size at most $\lfloor n/2\rfloor$. A part can be empty. For general DNNFs the count is $O(S)$ with size measured in gates plus wires.
\end{lemma}
\begin{proof}
Binary grouping preserves decomposability and takes $O(S)$ gates. Put $h=\lfloor n/2\rfloor$ and let $A_g$ be the syntactic variables at gate $g$. Write $F$ for the root predicate. Define the following condition on assignments $x$ outside $A_g$.
\[
 C_g(x)\quad\Longleftrightarrow\quad
  \text{every completion satisfying $g$ satisfies $F$.}
\]
The condition depends only on those outside variables. The proof uses it to define a cover and does not require an algorithm to compute it.

Start with a satisfying assignment at the root. If the root uses at most $h$ variables, its own models with the unused variables free form one product. Otherwise descend while maintaining a true gate $g$ with $|A_g|>h$ and a true $C_g$. The root satisfies these conditions. At an OR, follow a true child $u$. At an AND, descend to a child larger than $h$ if one exists. For an OR, any completion making $u$ true suffices at $g$. For an AND, the sibling's variables are disjoint from $A_u$, so it stays true when $A_u$ varies. This proves the context invariant whenever we descend.

If both AND children are small, use their two model sets and $C_g$ on the complement. If the chosen OR child $u$ is small, use its models and $C_g$. These two disjoint supports each have size at most $h$. Enlarge the first to $h$ while avoiding the second, then enlarge the second to $h$ using free variables. The remaining part has size $n-2h\le1$. This padding applies also at a small root. In every case the entire product satisfies $F$ by the definition of $C_g$.

The depth decreases at each descent. A leaf cannot be large. The products depend only on the stopping gate and, at an OR, the chosen child. One slot for a small root, one per gate and two per gate for the OR edges give the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{W:thm:dnnf}]
For part sizes $k_i\le n/2$ summing to $n$, a product covers at most $2^{\sum_i(k_i-j)_++3a}$ band points. For $j\le n/2$ we have $\min(k_i,j)\ge 2jk_i/n$, so $\sum_i(k_i-j)_+\le n-2j$. For $j>n/2$ all positive parts vanish. Using the same choices of $j$ and the same trivial equality case as above gives a logarithmic lower bound $\min(j,n-j)-O(\sqrt n)$, using the linear product count in Lemma~\ref{W:lem:three}.

A syntactic read-once branching program queries no variable twice along a root-to-terminal path. Replacing each query by an OR of the two successor functions conjoined with the corresponding literals yields a linear-size DNNF, since the queried variable cannot appear below the node. Both lower bounds therefore apply. For the upper bounds use a layered ordered diagram with at most $n+1$ times the peak residual width, and the same translation to DNNF.
\end{proof}

\section{Binary widths for every sequence of bit lengths}\label{W:sec6}
Here we remove the growth restriction on \(b\) for the two binary width estimates. The proof uses a finite variance bound and applies independently of the local limit argument. It does not require \(2^b\) to tend to infinity.

\begin{theorem}\label{W:thm:every}
Let \(b=b(n)\) be any sequence of nonnegative integers. Put \(\lambda=3(\lfloor\sqrt n\rfloor+1)\), \(d=\lambda+2\), and let \(e_{=}\) and \(e_{\le}\) denote the two exponents in Theorem~\ref{W:thm:cut}. With probability tending to one, simultaneously for every cut \(A\),
\[
\begin{aligned}
 2^{e_{=}-3d}&\le w_{f_=}(A)\le 2^{e_{=}+d}+1,\\
 2^{e_{\le}-3d}&\le w_{f_{\le}}(A)\le (n+1)2^{e_{\le}}+1 .
\end{aligned}
\]
\end{theorem}

\lead{Two distributions}
At fixed \(M\) write \(\mu_i\) for the conditional distribution of the weighted sum of \(i\) fair bits, given the \(i\) independent weights. Let \(\mathcal T\) average the translates by one uniform signed step from \(\{\pm1,\ldots,\pm M\}\). Put \(\nu_i=\mathcal T\mu_i\). All norms and inner products below use counting measure on the integers. Define
\[
\begin{aligned}
 E_i&=M\E\|\mu_i\|_2^2,&
 B_i&=M\E\langle\mu_i,\mathcal T\mu_i\rangle,&
 Y_i&=M\E\|\nu_i\|_2^2,\\
 V_i&=4(E_i-E_{i+1}),&
 Q_i&=4(B_i-B_{i+1}),&
 W_i&=4(Y_i-Y_{i+1}).
\end{aligned}
\]
Adding a bit averages a distribution with its translate by a fresh weight. Translation commutes with \(\mathcal T\), and symmetry makes \(\mathcal T\) self-adjoint. Expanding the two inner products and averaging the fresh weight gives
\[
 2E_{i+1}=E_i+B_i,\qquad 2B_{i+1}=B_i+Y_i.
\]
Taking differences yields \(2V_{i+1}=V_i+Q_i\) and \(2Q_{i+1}=Q_i+W_i\). For a translate \(\tau_v\) by \(v\),
\[
 V_i=\E\sum_{v=1}^M\|\mu_i-\tau_v\mu_i\|_2^2,\qquad
 W_i=\E\sum_{v=1}^M\|\nu_i-\tau_v\nu_i\|_2^2.
\]
Both are nonnegative and nonincreasing by convexity. Crucially \(\|\nu_i\|_\infty\le1/(2M)\), so \(Y_i\le1\), \(0\le B_i\le1\) and \(Q_i\le4\) from the start. The unshifted initial value is \(E_0=M\).

\lead{Returning to the original distribution}
For \(a,u\ge0\), induction on \(u\) in the recursion for \(Q\) gives \(Q_{a+u}\le4/2^u+W_a\). Define \(R_i=V_i-V_0/2^i\). Then \(R_0=0\) and \(2R_{i+1}=R_i+Q_i\), so \(R_i\le4\). Apply this recursion for \(u\) more steps starting at \(a+u\), using \(Q_{a+u+j}\le4/2^u+W_{a+j}\le4/2^u+W_a\). As \(V_0\le8M\), we get
\begin{equation}\label{W:eq:two}
                 V_{a+2u}\le 8M\,2^{-(a+2u)}+8\,2^{-u}+W_a .
\end{equation}
This separates the large initial energy from a distribution whose energy is bounded uniformly in the bit length.

\lead{A bound independent of \(M\)}
For positive integers \(t,j\) we have
\[
 tW_{i+t}+4Y_{i+t}\le4Y_i,\qquad
 jY_i\le1+3j4^j W_i .
\]
The first inequality telescopes. For the second, fix the weights and put \(g(v)=\|\nu_i-\tau_v\nu_i\|_2^2\), \(G=\sum_{v=1}^M g(v)\). Then \(g(v+w)\le2g(v)+2g(w)\). For \(0\le v\le M\), sum \(g(v)\le2g(w)+2g(v-w)\) over \(1\le w\le M\), using evenness and \(g(0)=0\), to obtain \(Mg(v)\le6G\). By adding one step of length at most \(M\) at a time, \(Mg(v)\le6\cdot4^jG\) for \(|v|\le jM\). Sum over \(v=1,\ldots,jM\) and use \(\sum_v\langle\nu_i,\tau_v\nu_i\rangle\le1\) on this interval. Taking expectations proves the bound.

For \(a\ge24j4^j\) we have \(aW_a\le4\), hence \(jY_a\le2\). It follows that \(jtW_{a+t}\le8\). Fix \(n\ge640000\) and \(n\ge96j4^j\). If \(b+3\lambda\le n\), apply~\eqref{W:eq:two} with \(u=2\lambda\) at time \(n-1\). Write the remaining index \(n-1-4\lambda=a+t\), where \(a=\lfloor n/4\rfloor\) and \(4t\ge n\). Using \(n\le2^\lambda\) gives
\begin{equation}\label{W:eq:uniform}
       jn V_{n-1}(2^b)\le16j/n+32.
\end{equation}
Here the argument displays the alphabet size. Letting \(n\) tend to infinity and then \(j\) increase proves uniform decay of \(nV_{n-1}\) in this range.

\lead{Rounding near and above the midpoint transition}
Set \(c=\min(b,n-3\lambda)\). If \(b>c\), the equality lower bound already follows from \(w_{f_=}\ge1\), since \(e_{=}\le3\lambda\). For comparison set \(j=\lfloor n/2\rfloor\), \(L=2^{b-c}\) and \(H=2^{c-j-1}\ge n\). Round each weight up to \(w'_i=\lceil w_i/L\rceil\). Equal block sizes make the rounded weights independent uniform draws from \(1,\ldots,2^c\). For a fixed assignment let \(z=2s(x)-W\) and let \(z'\) be its rounded discrepancy. Each signed summand changes by less than \(L\), hence \(|z-Lz'|\le nL\). If \(1-2H\le z'\le0\) then \(|z|<4HL\). The assignment or its complement therefore belongs to the original band of width \(2HL=2^{b-j}\). Each such fine assignment is charged at most twice. The rounded count is taken at \(j+1\), losing one power of two, and complementation loses at most one more. This accounts for \(d=\lambda+2\).

\lead{Combining the estimates}
The simultaneous interval estimate with slack \(d\) costs at most \(32/n\). For precision, the finite mass estimate used here is \texttt{LocalMass.uniform\_failure}. With \(n\ge640000\), \(1\le D\le M\), it bounds the probability of
\(
 |\mathcal N_D|2^\lambda M<D2^n
\)
by \(442368000\,nV_{n-1}(M)\). In the Lean proof this estimate follows from exposing the last weight and summing translation losses. For \(b=c\) use it at \(D=1\) and \(D=2^{b-\min(b,\lfloor n/2\rfloor)}\). For \(b>c\) the rounded comparison window alone suffices. The deterministic product argument now gives both inequalities in Theorem~\ref{W:thm:every} except on an event of probability at most
\[
 \frac{32}{n}+884736000\,nV_{n-1}(2^c).
\]
Equation~\eqref{W:eq:uniform} proves convergence to zero. The finite estimate is conservative and can exceed one at moderate \(n\). \hfill\(\square\)

\lead{What Lean proves about Part II}
The \texttt{RoundNine.Windows} theorems \texttt{bound} and \texttt{profiles} handle the two binary predicates. In \texttt{TenWidth}, \texttt{sandwich} proves~\eqref{W:eq:tag} for the sampled midpoint. The theorems \texttt{finite} and \texttt{profiles} add the sign rows to the simultaneous bounds for every bit schedule with the same failure estimate. The ternary row is encoded by its comparison and equality predicates on valid suffixes.

\texttt{TenBox.cover} proves the $3G+1$ product bound in a semantic binary gate model. The hypotheses give supports, local dependence, decreasing depth at large gates, and the OR or disjoint AND rule there. The proof now continues through the product count. For a covered band, the projection on each part lies inside a single window. To see this, splice a point of maximum projected weight on that part into any other point. The product still accepts the splice, so its mass is at most the threshold. The original point lies above the lower endpoint of the band. Subtracting the common complement gives the claimed window, with a strict lower endpoint. This applies even if the product accepts additional points below the band.

\lead{A finite gate bound} Set $d=3(\lfloor\sqrt n\rfloor+1)+2$. On the same event as the three width estimates in \texttt{ElevenBox.joint}, a binary circuit with $G$ gates satisfies the relevant inequality
\[
 \begin{aligned}
 2^{\min(b,(n-b)_+)}&\le(3G+1)2^{4d}&&\text{for equality},\\
 2^{\min(b,\lfloor n/2\rfloor)}&\le(3G+1)2^{4d}&&\text{for comparison}.
 \end{aligned}
\]
Three factors of $2^d$ pay for the three windows and one pays for the lower band count. When $n-b\le3d$ the equality inequality follows directly. The theorem \texttt{ElevenBox.syntactic} computes supports and semantics from constants, literals and binary gates with a decreasing level on every wire. Disjointness is required at AND gates. The theorem \texttt{ElevenBox.profiles} makes the failure probability tend to zero for every deterministic schedule of $b$. General fan-in, the branching-program and upper-bound translations, and the alternative local limit calculation remain written arguments.

\clearpage
\part{Two Exchange Classes at a Weighted Threshold}\label{part:exchange}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part III in brief.} We compare three descriptions of a weighted threshold on a finite set. They record the counts of selected items in interchangeable classes, the exact attainable sums, or the outcomes still possible after fixing a few coordinates. For each $h\ge1$ we construct $4h+2$ distinct positive odd weights with exactly two exchange classes at the midpoint. All sums are different and the set of sums has no nonconstant three-term arithmetic progression. Yet every assignment on at most $h$ coordinates passes both a strict range test and the necessary congruence given by all weight differences, even with the middle cardinality specified. We also characterize the coarsest partition preserving all three comparison outcomes and the minimum number of coefficient values in a real additive representation.}}
\bigskip

\section{When can two positions be exchanged?}\label{X:sec1}
For rational weights $w_1,\ldots,w_n$ and a rational threshold $T$ let
\[
 s(X)=\sum_{i\in X}w_i,\qquad F(X)=\side(s(X)-T).
\]
The domain consists of all $X\subseteq[n]$ whose cardinality belongs to a fixed set $\mathcal D$. This includes a single layer and the full cube. A swap stays within the specified domain. Thus failure of a transposition at an excluded cardinality provides no witness against exchangeability on the chosen domain. We retain the three values $-1,0,1$. For example, at weights $1,2,3$ and threshold $2$ on singletons, positions $1$ and $2$ agree on weak comparison but only position $2$ gives equality.

Two positions are \emph{exchangeable} if transposing them preserves $F$ throughout the domain. A partition $\mathcal P$ gives the profile $(|X\cap C|:C\in\mathcal P)$. We call it sufficient if equal profiles imply equal outcomes.

\begin{theorem}\label{X:th:structure}
Exchangeability partitions the positions into classes, consecutive in any order of nondecreasing weights. A partition is sufficient if and only if it refines these classes. Replacing every weight by the mean of its class preserves $F$ with the same threshold. The number of classes is the minimum number of distinct coefficients in any representation
\[
 F(X)=g\left(\sum_{i\in X}v_i\right),\qquad v_i\in\mathbb R,
\]
even with an arbitrary function $g$ on the reals.
\end{theorem}

\begin{proof}
The permutations preserving $F$ form a group because the domain is invariant. Conjugating transpositions gives transitivity of exchangeability. Internal permutations of each class are generated by its transpositions. Two sets with the same profile for a refining partition are therefore related by permutations preserving $F$. Conversely, transposing a pair in a single part leaves the profile unchanged. This proves the equivalence.

For consecutiveness, take $w_i\le w_j\le w_k$ with $i,k$ exchangeable. To compare $i$ with $j$, first consider a context containing none of the three. The outcomes for adding $i$ or $k$ agree, and monotonicity places the outcome for adding $j$ between them. If the context contains $k$, first remove $k$. The pairs $\{i,j\}$ and $\{j,k\}$ give equal outcomes. The weight of $\{i,k\}$ lies between theirs. In both cases all comparisons use the same cardinality. Hence $i,j$ are exchangeable, and so are $j,k$.

Now average $s(\pi X)$ over independent uniform permutations within the classes. The average equals $\sum_{i\in X}\bar w_i$, where $\bar w_i$ is the mean of its class. For each fixed $X$, the summands in this average of scores all lie in one convex set among $(-\infty,T)$, $\{T\}$, $(T,\infty)$. The outcome is preserved. Finally, $v_i=v_j$ in any representation makes the pair exchangeable. Thus different classes require different coefficient values, and the class means attain the minimum.
\end{proof}

\lead{A change of domain} Take weights $(1,2,4)$ and threshold $3$. On singletons alone the first two positions form one class, with mean $3/2$. On the full cube their exchange still preserves all outcomes. The pair of small weights sums to exactly three both before and after averaging, and either small weight together with four lies above the threshold. If the domain consists only of the empty and full sets, all three positions are exchangeable. Thus the minimum number of coefficient values depends on the allowed cardinalities. The averaging operation preserves the comparison even when it changes individual scores.

\lead{Relation to weighted games}
In a simple voting game, the desirability relation and its equivalence classes describe voters of the same type. Count vectors for complete games are classical~\cite{games}. Kurz and Samaniego~\cite{two} characterize and enumerate simple games with two types. Here we prescribe additional arithmetic properties of the scores realizing those types. Freixas and Kurz~\cite{integer} study minimum integer representations, a different objective from minimizing how many coefficient values occur. The group averaging argument above is elementary. We include it to specify exactly which information is preserved on a restricted domain with a separate equality outcome. The construction below concerns how little this symmetry can reveal about the distribution of the scores themselves.

\section{A midpoint with two classes}\label{X:sec2}
From now on the indices are $0,\ldots,n-1$. At a partially specified selection let $P$ be the fixed selected set and $Z$ the fixed unselected set, with $P\cap Z=\varnothing$. Write $J$ for the remaining positions. For a prescribed total cardinality $m$, let $r=m-|P|$ and $U=T-s(P)$. The strict range test asks whether the minimum and maximum weights of $r$-subsets of $J$ lie strictly on opposite sides of $U$. The difference congruence is
\[
 U\equiv r w_j\pmod{\gcd\{|w_i-w_j|:i\in J\}},\quad j\in J .
\]
It is necessary for equality since every $r$-subset sum differs from $rw_j$ by a sum of differences. The modulus is independent of the reference position $j$, by subtraction. In our construction it is always positive.

\begin{theorem}\label{X:th:family}
For each $h\ge1$, let $m=2h+1$ and $n=2m$. There are $n$ distinct positive odd integers with an integer midpoint $T=\frac12\sum_i w_i$ such that
\begin{enumerate}
\item No subset has weight $T$. There are exactly two exchange classes both on the cube and on the layer of size $m$.
\item All $2^n$ subset sums are distinct. If $s(X)+s(Z)=2s(Y)$, then $X=Y=Z$.
\item For every fixing of at most $h$ coordinates, the strict range test on the layer of size $m$ succeeds, and the difference congruence holds with modulus exactly two.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $L=\{0,\ldots,m-1\}$ and $H=\{m,\ldots,2m-1\}$. Set
\[
 R=\sum_{i=0}^{n-1}3^i=(3^n-1)/2,\quad
 D=6R+2,\quad A=(m+2)D,\qquad
 w_i=A+D\,\mathbf 1_{i\in H}+3^i.
\]
Since $n$ is even, $3^n\equiv1\bmod 8$, so $4\mid R$ and $D\equiv2\bmod 4$. All weights are odd, strictly increasing, and
\[
 T=mA+(mD+R)/2
\]
is an odd integer because $m$ is odd.

\emph{Outcomes.} A set of size at most $m-1$ has weight at most $(m-1)(A+D)+R<T$. Indeed the difference between $T$ and this upper bound is $(m/2+3)D-R/2>0$. Complementation handles sizes above $m$. For $|X|=m$ and $j=|X\cap H|$,
\[
 s(X)-T=(j-m/2)D+\sum_{i\in X}3^i-R/2.
\]
The first term has magnitude at least $D/2$ and the rest has magnitude at most $R/2<D/2$. Thus $j\le h$ gives a negative sign and $j\ge h+1$ gives a positive one. For any one low and one high position, choose $h$ other low and $h$ other high positions. Adding one of the pair gives different signs. This witnesses inequivalence on the middle layer itself. Within each group every transposition preserves the sign on the full cube.

\emph{Exact sums.} Modulo $D$ only the ternary contribution remains. It lies in $[0,R]$ and its digits recover the set. For a three-term progression both ternary sides lie in $[0,2R]$ with $2R<D$, hence they are equal as integers. There are no base-three carries. Coordinate by coordinate, $x_i+z_i=2y_i$ for Boolean digits forces $x_i=y_i=z_i$.

\emph{Range after fixing.} In either class at most $h$ ones and at most $h$ zeroes have been fixed. Its achievable total count therefore includes both $h$ and $h+1$. The profiles $(h,h+1)$ and $(h+1,h)$ have total $m$ and opposite signs, proving the strict inequalities.

\emph{Congruence after fixing.} Each run of $2h+1$ positions contains $h$ disjoint adjacent pairs. Hitting every such pair in both runs requires at least $2h$ fixed positions. Some adjacent pair remains free in a single run, giving difference $2\cdot3^i$. There is also a free low index and a free high index both at least one, since each run retains at least $h+1$ positions. Their difference is $D$ modulo three, hence nonzero modulo three. All differences are even. The gcd is therefore two. As $T$ and $m$ are odd, $U$ and $r$ have the same parity, which proves the congruence.
\end{proof}

\section{What the two descriptions retain}\label{X:sec3}
For $h=1$ we get $R=364$, $D=2186$, and the weights and midpoint are
\[
 (10931,10933,10939\mid 13143,13197,13359),\qquad T=36251 .
\]
Pin the first low position to one. At total cardinality three the selections with indices $\{0,1,3\}$ and $\{0,3,4\}$ give $35007$ and $37271$, respectively. The difference congruence passes. The sign is nevertheless fixed once the number of high positions selected is specified. This conclusion holds for every fixing in Theorem~\ref{X:th:family}.

\begin{corollary}
Exactly $2^{n-1}$ ordinary finite arithmetic progressions are necessary and sufficient to express the attainable sums in Theorem~\ref{X:th:family} as a union.
\end{corollary}
\begin{proof}
A progression contained in the set has at most two distinct elements. Conversely pair the $2^n$ distinct sums arbitrarily and use each pair as a two-term progression.
\end{proof}
The ternary digits implement the familiar carry-free argument for sets without three-term progressions, as in the sequence $S(1)$ of Odlyzko and Stanley~\cite{stanley}. The common translation and the gap between the two runs force the two-class comparison while retaining that argument. The corollary concerns exact unions with no subtraction. It gives no lower bound for arbitrary representations or for finding the classes.

\lead{What Lean proves about Part III}
For a cardinality predicate and rational weights, the Lean declarations \texttt{Exchanges.coarsest} and \texttt{Exchanges.class\_mean} give the profile criterion and class averages. The declaration \texttt{Exchanges.real\_minimum} gives the bound for arbitrary real coefficients and an arbitrary numerical readout. The supplementary theorem \texttt{translated\_ap} in \texttt{FiveLocal.lean} excludes nontrivial three-term progressions assuming the stated tag residues and room below the modulus. The checks of these assumptions, the two classes and the local tests for this family use the text. We make no running-time claim for recovering an unknown partition.

\clearpage
\part{Exact Recovery from Primitive-Root Evaluations}\label{part:roots}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part IV in brief.} An integer vector of length $2^m$ is known only through exact evaluations of its polynomial at primitive $2^{m+1}$-st roots in prime fields. Suppose all low-bit unfoldings have rational rank at most $r$. We give a randomized reconstruction of an exact rational tensor train using at most $4mr^2$ evaluations in total at any prescribed confidence $1-\delta$. Higher confidence increases the field size and the sampling budget. The bit complexity outside the oracle is polynomial in $m$, the coefficient bit bound, $r$ and $\log(1/\delta)$. Two short orbits of conjugates identify a row basis in characteristic zero. A finite set of minors then protects the adaptive sequence of pivot choices under reduction to a prime field. A separate test bounds the probability of accepting a fixed incorrect train. The oracle model requires exact values in fields chosen by the reconstruction procedure.}}
\bigskip

\section{Input and result}\label{R:sec1}
A discrete Fourier measurement mixes all entries of an array. Tensor cross interpolation instead reads selected entries or fibers. Can one obtain the row bases needed for exact interpolation when every observation is a value at a primitive root? A primitive root of power-of-two order is useful twice. Its powers separate successive bit positions, and its conjugates detect rational dependencies even though no coefficient is directly visible.

Let $m,r,B$ be integers with $m,r\ge1$ and $B\ge0$. Set $H=2^m$, $M=2H$, and
\[
 P(z)=\sum_{x=0}^{H-1} f_x z^x,\qquad f_x\in\Z,\quad |f_x|\le2^B.
\]
At split $d$, let $U_d(u,v)=f_{u+2^d v}$ with $0\le u<2^d$ and $0\le v<2^{m-d}$. The known bound is $\rk_{\Q}U_d\le r$ for all $d$, with $r\ge1$. For any requested prime $p\equiv1\bmod M$ and element $\rho\in\F_p$ of order $M$, the oracle returns $P(\rho)\bmod p$. Evaluation access to the residue of $P$ modulo $z^H+1$ is equivalent on these inputs. All logarithms denoted by $\log$ below are base two.

A rational tensor train is a sequence of matrix pairs $A_d(0),A_d(1)$ of compatible sizes, starting with one row, and a terminal column $c$. For $x=\sum_{d=1}^m b_d2^{d-1}$ its output is
\[
 A_1(b_1)A_2(b_2)\cdots A_m(b_m)c .
\]
Its width is the maximum internal dimension, with width one allowed for zero.

\begin{theorem}\label{R:thm:main}
Given the stated oracle and bounds and $0<\delta<1/2$, set $t=\lceil\log(1/\delta)\rceil$. A randomized procedure returns a width-at-most-$r$ rational train for all $f_x$ with probability at least $1-\tfrac34\,2^{-t}$. It uses at most $4mr^2$ oracle calls in total on every run. Its bit cost apart from the oracle is polynomial in $m,B,r,t$. The bit length of every oracle argument is polynomial in the same parameters.
\end{theorem}

The parameter $t$ may be supplied directly. On bad random choices the algorithm can abort or return an incorrect train. There is no rounding of approximate complex samples in the model. The rank bound is an input promise. An economical evaluation rule for $P$ does not itself give such a bound.

\lead{Related work}
The relation between unfolding ranks and train dimensions is classical~\cite{tt}. TT-cross interpolates from selected array entries~\cite{cross}. \href{https://arxiv.org/abs/2311.12554}{Lindsey (2024)} studies quantized tensor trains via multiscale polynomial interpolation of functions. We ask for exact integer coefficients given only modular evaluations. Here even the basis rows are hidden. The procedure recovers their dependencies from whole-polynomial evaluations. Cyclotomic identity testing uses norms and conjugates to control zero tests~\cite{cit}. We need simultaneous preservation of a sequence of matrix ranks and rational coordinates. This requires tracking which tests the adaptive procedure would make in characteristic zero.

\section{Two short orbits}\label{R:sec2}
\begin{lemma}\label{R:lem:orbit}
Let $K/F$ be finite Galois and $\alpha\in K^\ell$. The matrix with rows $\sigma\alpha$, $\sigma\in\Gal(K/F)$, has rank over $K$ equal to the dimension of the $F$-span of the entries of $\alpha$. If the group is cyclic with generator $\sigma$, the first $\ell$ powers starting with the identity suffice. If it is generated by $\sigma$ and a commuting involution $\tau$, take both $\sigma^j$ and $\tau\sigma^j$ for $0\le j<\ell$.
\end{lemma}
\begin{proof}
The orbit row space is stable under the group. Its unique reduced row echelon basis is fixed entrywise, hence lies in $F^\ell$. The kernel therefore has a basis over $F$ and its vectors over $F$ are precisely the $F$-relations of the entries. This proves the rank assertion. For the short list, group successive powers into blocks, using two rows per block when $\tau$ occurs. As soon as a block adds no dimension, the preceding span is stable under $\sigma$ by shifting the blocks. It is already stable under $\tau$. Finite order also gives stability under inverses. If every one of the first $\ell$ blocks increases dimension, the span is full. This includes a zero starting vector through the first case.
\end{proof}

\subsection{What one split requires}
Work first in $\Q(z)$ with $z$ primitive of order $M$. At depth $d-1$ retain indices of independent actual rows $g_i$ of $U_{d-1}$ spanning its row space. Also retain their coordinate matrix $L$, represented implicitly by the preceding train. The selected prefixes give identity rows of $L$. For a nonzero vector begin with the full row and $L=(1)$. We discuss zero below.

Splitting $g_i$ into its even and odd subsequences $h_{i,b}$ gives a matrix $D$ of $\ell\le2r$ actual rows of $U_d$. In consistent row order
\[
 U_d=(L\otimes I_2)D \quad\text{after ordering the rows as pairs }(u,b).
\]
In particular $D$ spans the new rows. Define
\[
 \begin{aligned}
 E_i(X)&=\sum_{u<2^{d-1}}L_{u,i}X^u,&
 E_{i,b}(X)&=X^{b2^{d-1}}E_i(X),\\
 H_{i,b}(Y)&=\sum_v h_{i,b}(v)Y^v .
 \end{aligned}
\]
With $q=2^{m+1-d}$ and $y=z^{2^d}$ of order $q$ we have
\begin{equation}\label{R:eq:split}
 P(z)=\sum_{i,b} E_{i,b}(z)\,H_{i,b}(y).
\end{equation}
The $E_{i,b}$ have independent rational coefficient vectors by the identity rows and disjoint halves of the exponent interval. They can be evaluated together without expanding $L$. Multiply the known transitions $A_j(0)+z^{2^{j-1}}A_j(1)$ for $j<d$, then use the two shifts. The dimensions never exceed $r$.

\subsection{Inner orbit with the suffix root fixed}
The degree of $\Q(z)$ over $\Q(y)$ is $2^d$, also for $q=2$. Thus the powers below $2^d$ form a basis over $\Q(y)$. The coefficient vectors of the $E_{i,b}$ remain independent under field extension, so their values at $z$ are independent over $\Q(y)$.

For $q\ge4$, the subgroup fixing $y$ consists of exponents congruent to one modulo $q$. It is generated by $1+q$. In fact
\[
 v_2((1+q)^{2^j}-1)=\log q+j
\]
by repeated squaring since each intermediate power is one modulo four. The order is $2^d$, the full subgroup size. For $q=2$ use $5,-1$ for the full group of odd residue classes modulo $M$. Squaring from $5=1+4$ shows that powers of five exhaust the residues one modulo four, and negation gives the other half. Trivial generators can be omitted.

Apply Lemma~\ref{R:lem:orbit} to the vector of the $E_{i,b}(z)$. For $q\ge4$ take the $\ell$ powers of $1+q$ starting at exponent index zero. For $q=2$ take both signs of $5^j$ for $0\le j<\ell$. These substitutions in~\eqref{R:eq:split} give a full-column-rank system with the same unknowns $H_{i,b}(y)$. This reasoning applies to any primitive lift of the chosen $y$.

\subsection{Outer orbit with the suffix root varying}
Each $H_{i,b}$ has degree below $q/2=[\Q(y):\Q]$. Evaluation at $y$ is injective on this rational coefficient space. Let $s=\min(\ell,r)$. When $q\ge4$ take
\[
         y^{\pm5^j},\quad 0\le j<s,\qquad
         \text{with respective lifts }z^{\pm5^j}.
\]
Use one lift of $-1$ when $q=2$. Let $V$ list the recovered values of the $\ell$ polynomials in columns, with one row per chosen suffix point.

To justify shortening the list, fix a rational row basis $I$ of $D$ in the analysis. Its size $k$ is at most $s$ by the rank promise. For $k>0$, apply Lemma~\ref{R:lem:orbit} to these $k$ values alone. The first $k$ signed blocks already make the columns on $I$ independent. When $q=2$ the polynomials are constants, so a single row suffices. Every rational row relation holds on all the probes. Writing $D=CD_I$ gives $V=V_I C^\top$. Thus a subset of columns has the rank of the corresponding rows of the rational matrix $C$, by independence of $V_I$ and invariance of rational rank under field extension. This is the same subset rank as in $D$. If $k=0$ all columns vanish. No step needs advance knowledge of $I$ or $k$.

The inner systems therefore require at most $2s\ell$ oracle calls at an ordinary split and $2\ell$ at the final split. Repeated points may be reused. In particular, for $m=1$ both primitive fourth roots already suffice.

\subsection{A fixed sampling schedule}
There is a convenient alternative to varying the probe count with the current rank. It also covers the zero tensor. At every ordinary split $1\le d<m$ take $r$ outer indices with both signs and $2r$ inner indices. At the final split put both signs among the inner indices. In formulas, for a primitive root $z$ of order $M=2^{m+1}$ and $q=M/2^d$, the samples are
\[
\begin{array}{ll}
 d<m & z^{\epsilon 5^i(1+q)^j},\quad 0\le i<r,\quad0\le j<2r,\quad\epsilon=\pm1,\\[2pt]
 d=m & z^{\eta 5^j},\quad 0\le j<2r,\quad\eta=\pm1 .
\end{array}
\]
The suffix root is $z^{\epsilon 5^i2^d}$ in the first case and $-1$ in the second. All exponents are odd. To use common array shapes, keep both sign indices throughout. The inner sign is unused at ordinary splits and the outer slot is unused at the final split. Evaluate each distinct exponent once per split and copy its value to the repeated slots. There are at most $4r^2$ distinct requests at an ordinary split and $4r$ at the last one. In particular, both signs at the last split appear in each inner system.

\lead{Where the two ranks come from}
Write $C$ for the coordinates of the candidate rows in the new basis. On a retained row its coordinate vector is a unit vector. Thus the coefficient of $X^{u+2^{d-1}b}$ in the next prefix polynomial indexed by $j$ is
\[
                 \sum_i L_{u,i}\, C_{(i,b),j}.
\]
At a retained old prefix $u$ this reads off a row of $C$. At a retained child it gives the new identity row. Starting with the constant polynomial one, induction proves the identity restriction at every depth. Before the multiplication by $C$, the two bit choices occupy disjoint coefficient ranges. Their coefficient rows are therefore independent. The outer test uses the retained suffix rows themselves, independent by their selection. At the last split they are constants, so an independent set contains at most one nonzero row.

The orbit lemmas apply to those two rational coefficient matrices in the cyclotomic field. Given the prescribed complex primitive root, embed that field by sending its generator to the root. A nonzero square minor witnessing independence remains nonzero under this map. Thus the ranks hold in the complex field used to bound the minors. This argument also applies when the retained set is empty.

\subsection{Transition and terminal data}
Scan the columns of $V$ in increasing numerical order of the new low-bit prefix, retaining each column independent of its predecessors. Let $I$ be their indices. Express all columns in this basis. The transpose of the coordinate array gives $C$ with $D=CD_I$. The coordinates are rational by uniqueness and the corresponding rational row relation. The rows of $C$ indexed by $(i,b)$ give $A_d(b)$. A retained row corresponds to the old retained prefix followed by its bit. This restores the identity rows for the new prefix coordinates. The last suffixes are scalars, which give $c$. For every retained index $i$ the decoded row relation reads
\[
        g_i(b+2v)=\sum_{j\in I} A_d(b)_{ij}\,g'_j(v),
\]
where $g'_j$ is the retained child row. Induction from the terminal columns proves the output identity for every bit string, with the low bit consumed first. At the first split the same initialization works even without knowing whether $P=0$. An observed rank of zero returns a canonical zero proposal. In characteristic zero this happens precisely for the zero vector.

\lead{Example}
For $m=2$ and $f=(1,3,2,6)$ the first two actual rows are $(1,2)$ and $(3,6)$. At $y$ of order four, the decoded column values are $1+2y$ and $3+6y$. Their ratio is three. With the first pivot, the two transitions are $(1,3)$ and $(1,2)$, listing the two scalar choices at each bit, and the terminal is one. This example has no zero coefficients.

\section{Which modular computations agree?}\label{R:sec3}
Reducing the orbit lemma directly to a split prime would be invalid. For $M=8$, $p=17$, the element $2$ has order eight and $X-2$ vanishes at $2$ but takes value $6$ at $2^3$. There is no field automorphism over $\F_{17}$ interchanging the two points. Instead we protect nonzero determinants from one characteristic-zero run.

\subsection{Heights}
Two dimensions enter the proof. The number of candidate rows is at most $\lmax=2r$, whereas the size $k$ of any retained basis is at most $r$. Use
\[
                         D_0=r!\,2^{Br}.
\]
Every entry of $C$ and of the full prefix coordinate matrix in an actual row basis has numerator magnitude and positive denominator at most $D_0$. Indeed, restrict the $k$ independent integer rows to $k$ columns on which they are invertible. Replacing one basis row by the row being expressed still leaves all entries bounded by $2^B$. Both determinants in Cramer's rule are therefore bounded by $k!2^{Bk}\le D_0$, and reduction of a fraction can only decrease this bound. No such columns are queried. For $k=0$ the coordinate claim is empty. The terminal scalars are bounded by $2^B\le D_0$.

For each inner system in the characteristic-zero run select a nonzero full-column minor. For each outer system of positive rank select a nonzero minor on the entire greedy pivot set. We give a common denominator bound which is independent of the number of previous transitions.

\lead{One determinant at each depth}
At the split numbered $d$, put $e=d-1$. For $e>0$, let $B_e$ consist of the retained rows of $U_e$, in their actual order. Choose one column set $J_e$ for which $Q_e=B_e[:,J_e]$ is square and nonsingular. Set $\Delta_e=\det Q_e$. For every prefix $a<2^e$ and pivot index $i$, let $c_{ai}$ be the determinant obtained by replacing row $i$ of $Q_e$ by $U_e[a,J_e]$. Then
\[
 0<|\Delta_e|\le D_0,\qquad |c_{ai}|\le D_0,\qquad
 \Delta_e L_{a,i}=c_{ai}.
\]
Indeed $U_e=LB_e$. Expansion in the replaced row leaves only term $i$, since each other term repeats a row. The same columns serve every prefix at this depth. At depth zero take $\Delta_0=1$, $c_{00}=1$, even for a zero input. A later empty basis has determinant one and no inner columns.

For a lift $z^u$, the cleared entry for pivot $i$ and bit $\beta$ is the value at $z$ of the integer polynomial
\[
  X^{u\beta 2^e}\sum_{a<2^e} c_{ai} X^{ua}.
\]
To check that this identity survives specialization, fix any suffix column $v$. The prefix recurrence at a field element $w$ satisfies
\[
  \sum_{a<2^e} U_e[a,v]w^a = \sum_i E_i(w) B_e[i,v].
\]
Split the next prefix range into two halves and substitute the row relations to prove this by induction. Only the transition denominators need be units. Apply determinant linearity on $J_e$ to the displayed identity. It gives $\sum_a c_{ai}w^a=\Delta_e E_i(w)$ in the same field, without assuming independence after reduction. For the allowed primes $\Delta_e$ is a unit as well.

At every complex conjugate the powers have modulus one. An inner entry after clearing is bounded by $2^{d-1}D_0$. Each outer entry is integral and bounded by $2^{m-d}2^B$. Hence a single bound for both is
\[
             U=2^{m-1}D_0 .
\]
The alternative of multiplying all earlier transition denominators gives the larger bound $2^{m+B+1}D_0^{1+2mr^2}$. The single minor above is a proof witness. Its columns and the full prefix matrix are never requested from the oracle. Set
\[
 J=1+\left\lceil\log(\lmax!U^{\lmax})\right\rceil,\qquad N=(m+1)(2\lmax+2).
\]
At each split there are at most $2\ell$ inner systems and one outer system, so $N$ bounds the number of chosen minors. Every selected determinant has magnitude at most $2^J$ at every conjugate by the permutation expansion.

\begin{lemma}\label{R:lem:good}
Among primes $p\equiv1\bmod M$ with $p>2D_0^2$, at most $NHJ/a$ primes of size at least $2^a$, $a\ge1$, kill any selected minor at any primitive modular root.
\end{lemma}
\begin{proof}
A selected determinant is a nonzero element of $\Z[z]$. Its norm is a nonzero integer of absolute value at most $2^{HJ}$, since the cyclotomic degree is $H$. For an order-$M$ element $\rho$, the substitution $z\mapsto\rho$ defines a ring homomorphism because $\rho^H+1=0$. If one factor of the product of conjugates vanishes under that map, the prime divides the norm. An integer of the displayed height can have at most $HJ/a$ distinct prime divisors of at least $a$ bits in the logarithmic sense. Sum over the chosen minors.
\end{proof}

\subsection{Path agreement}
Call a prime satisfying the size and progression conditions \emph{good} if none of the selected minors is killed. Evaluate the same systems in its field using $\rho$ in place of $z$. We prove inductively that the prefix indices and all transitions agree with reduction of the characteristic-zero choices.

At the first step the only prefix coefficient is one. Given agreement at a step, all previous denominators are units, and the prefix evaluations agree under reduction. The reductions of the true suffix values solve the inner systems. Their protected full-column minors imply uniqueness. Thus the computed outer matrix is the reduction of $V$.
Every pivot column stays independent of its predecessors in the pivot set, because the full pivot minor survives. Every skipped column has a true expression in earlier pivot columns. Its coefficients are rational with denominators bounded by $D_0$, so this expression survives as well. No new pivot can appear. Uniqueness gives the reduced coordinates, the very same prefix indices and the same list lengths at the next step. Internal elimination row swaps are immaterial. In the zero case the exact zero solution of the inner systems gives only zero columns.

This proof uses only the witness list of the one characteristic-zero run. Taking a union over every possible path of a faulty computation would incur an unnecessary cost. The integer minors controlling rational heights and the cyclotomic minors controlling the probes play different roles.

\subsection{Lifting}
If $p>2D_0^2$, two reduced fractions with numerator magnitude and positive denominator at most $D_0$ cannot be equal modulo $p$ unless equal over $\Q$, by cross multiplication. For a residue $v$ and a true fraction $c/d$, put $k=(dv-c)/p$. Then
\[
 \left|v/p-k/d\right|=|c|/(pd)<1/(2d^2).
\]
Since $\gcd(c,d)=1$ and $p>d$, $k/d$ is reduced. The continued-fraction criterion identifies it among the convergents of $v/p$~\cite{wang}. Test each candidate by $c=dv-kp$ and the bounds, including the exact convergent when $c=0$. Equivalently the nearest fraction to $v/p$ of denominator at most $D_0$ is $k/d$. Its error is at most $D_0/(pd)<1/(2D_0d)$. Every distinct candidate of denominator $e\le D_0$ is at distance at least $1/(de)$ from $k/d$. This proves the nearest-fraction rule even at the ends of the interval. The continued-fraction search is polynomial in $\log p$. Lift an integer terminal by its centered representative.

\section{Sampling and total cost}\label{R:sec4}
\begin{lemma}\label{R:lem:density}
For powers of two $M$ and $x=2^a$ with $a$ sufficiently large and $\log M$ at most a sufficiently small constant times $\sqrt a$, the number of primes $p\equiv1\bmod M$ in $[x,2x)$ is $\gg x/(Ma)$, with absolute constants.
\end{lemma}
\begin{proof}
Use the prime progression estimate in Vaughan~\cite[Chapter 11, Corollary 20, (33) and (35)]{vaughan} at the two endpoints. It gives the logarithmic integral divided by $\varphi(M)$, an error $O(x\exp(-c\sqrt{\ln x}))$, and a possible real exceptional character term.

For $M\ge8$ every real character on the odd units factors through modulus eight. The squares are precisely the classes one modulo eight. Necessity follows from squaring an odd number. For sufficiency lift an odd square root modulo $2^j$, $j\ge3$, to the next modulus by choosing between $u$ and $u+2^{j-1}$, whose squares differ by $2^j$ modulo $2^{j+1}$. A real character is trivial on squares. Thus only finitely many primitive real characters can induce an exceptional character here. Their $L$-functions are nonzero at one, so any exceptional zero is bounded away from one by an absolute constant. Smaller moduli are finite cases. The exceptional term is absorbed for large $x$. In the stated range the exponential error is smaller than the differenced main term of order $x/(M\ln x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{R:thm:main}]
Put $k=t+2$ and $R=2^k$. We increase the prime range before any measurements. Let $\mathcal P$ be the eligible primes in $[2^a,2^{a+1})$. Fix a sufficiently large absolute integer $A$ from Lemma~\ref{R:lem:density} so that
\[
       2^{a+1}\le AM(a+1)|\mathcal P|
\]
in its range. Here is the precise uniformity used in the lemma. With $c_1$ from Vaughan's Theorem 16 we can impose $\ln M\le(c_1/2)\sqrt{\ln x}$. At both $x$ and $2x$ the ratio of the quoted absolute error to $x/(M\ln x)$ is then $O(\ln x\exp(-(c_1/2)\sqrt{\ln x}))$. The exceptional contribution in the difference is negligible by the fixed conductor argument above. The two endpoints are composite for $a\ge2$.

Choose $a$ large enough that $a\ge m+1$, $2^a>2D_0^2$ and
\begin{equation}\label{R:eq:bigpool}
             16RAMNHJ\le2^{a+1}.
\end{equation}
Impose also $a\ge C(m+1)^2$ with an absolute $C$ covering the density range and the minimum $a$. The least such integer satisfies
\[
  a=O\big((m+1)^2+\log(D_0+1)+\log(NJ+2)+t\big).
\]
We use existence constants $A,C$ and give no practical numerical calibration. Lemma~\ref{R:lem:good} bounds the exceptional fraction by
\[
  \frac{NHJ}{a|\mathcal P|}\le
  \frac{AMNHJ(a+1)}{a\,2^{a+1}}\le \frac1{8R}.
\]
The weaker bound $1/R$ suffices. The large number $R$ enters only through its bit length.

\lead{Sampling before the first query}
The progression has $D=2^a/M$ candidates $2^a+1+jM$, $0\le j<D$. Uniform sampling uses exactly $a-m-1$ bits. Test primality by a deterministic polynomial-time test~\cite{aks}. Stop at the first prime, with a cap of $A(a+1)k$ independent draws with replacement. Put $H_0=A(a+1)$ and $p_0=|\mathcal P|/D$. Since $H_0p_0\ge1$, Bernoulli's inequality gives
\[
 (1-p_0)^{H_0}\le(1+p_0)^{-H_0}\le(1+H_0p_0)^{-1}\le\tfrac12 .
\]
Exhaustion has probability at most $1/R$. Each eligible prime has exactly the same probability of appearing first at any fixed draw. Conditional on finding one, it is uniform in $\mathcal P$.

For that prime $p$, put $W=2^{\lceil\log(p-1)\rceil}$. On each of $3k$ fresh independent attempts draw a uniform integer $g$ from $1$ through $W$. A value $g\ge p$ consumes the attempt. Otherwise form $\rho=g^{(p-1)/M}$ and accept if $\rho^H=-1$. This is equivalent to order $M$, since $M$ is a power of two. At most $(p-1)/2$ nonzero elements solve $g^{(p-1)/2}=1$. Thus at least a quarter of the $W$ strings succeed, and exhaustion costs at most $(3/4)^{3k}\le1/R$.

Abort on either exhaustion. The probability of exhaustion or an exceptional prime is at most $3/R=\tfrac34\,2^{-t}\le\delta$. Every remaining run permits any accepted primitive root. Only now do we invoke the decoder, once.

Use the inner and outer systems and lift as proved above. Abort a trial on a singular inner system, inconsistency, excess rank, or failed lift. The caps guarantee polynomial work on bad runs too. Exponents are reduced modulo $M$, computed by modular powering with polynomially many bits. Before every split enforce the current width cap and use $s=\min(\ell,r)$ even on faulty histories. Since $\ell\le2r$, the total query count is at most
\[
             4(m-1)r^2+4r \le 4mr^2.
\]
The last term covers the two signs at the one suffix point. Forming all prefix evaluations costs $O(m^2r^4)$ field operations using dense matrix-vector products. At most $O(mr)$ systems of dimension $O(r)$ add $O(mr^4)$ field operations. Bit operations on field elements, primality tests, lifting and output handling have polynomial cost. These coarse bounds include rebuilding the prefix evaluation separately for every query.

The two sampling caps cost polynomially many bit operations in $a,k$. The algorithm uses a deterministic pivot order and reduced fractions. The proof needs agreement with the rational reference pivots on a good run. It never compares outputs of different runs. For $m=0$ a single centered lift at $-1$ suffices with a prime larger than twice the coefficient bound.
\end{proof}

\subsection{Checking a supplied recovery record}

There is also a way to verify a proposed output without trusting the elimination choices. At each level let $A$ be the numerical labels of the children of the previous pivots. Write $B_{ia}$ for the proposed field values at outer index $a$, $S\subseteq A$ for the claimed pivots and $C_{ij}$ for the proposed rational transition to $j\in S$. The initial pivot is $0$. Reconstruct each inner design $X_a(i,t)$ from the earlier transitions and the prescribed points. Use zero rows outside $A$.

\begin{enumerate}
\item Check every observed value against $\sum_{i\in A} B_{ia}X_a(i,t)$, including repeated occurrences of one evaluation.
\item Obtain field rows $Y_{ja}$ and check $\sum_a B_{ia}Y_{ja}=\mathbf1_{\{i=j\}}$ for $i,j\in S$. This certifies independence. Such rows exist on a valid grid by inverting an independent minor. An implementation can apply the same row operations to an identity matrix.
\item Check the prescribed rational height bound and every field equation
$\sum_{j\in S}\overline{C}_{ij}B_{ja}=B_{ia}$, with the bar denoting reduction. For $i\notin S$ require $C_{ij}=0$ whenever $j\ge i$. These earlier pivots span each omitted row. Independence now forces the greedy order.
\item At the last level check the height and residue of each proposed terminal value against its constant row. The formal test needs agreement at one outer index per pivot. On a valid grid, the terminal rows are constant.
\end{enumerate}

The empty basis is permitted. The test is conditional on the rank promise, correct observations and a valid grid. An exceptional prime may destroy independence of the intended rows before the record is formed. Passing the test alone cannot rule that out. Verifying a record uses the same samples. With $O(r)$ indices on each axis, direct checks cost $O(r^3)$ field operations per level once the designs are available. Rebuilding every prefix separately at every requested point costs $O(m^2r^4)$ field operations across the levels, apart from forming points and treating rational entries.

\section{An independent check of a fixed output}\label{R:sec5}
Take a rational train fixed before drawing a new prime. Clear both matrices of each layer by the same positive factor and the terminal by its own factor. Write $D'$ for the product of those factors, $B_i(0),B_i(1)$ for the integer matrices and $v$ for the integer terminal. With the induced maximum absolute row-sum norm, put
\[
 C=\|v\|_\infty\prod_{i=1}^m
      \big(\|B_i(0)\|_\infty+\|B_i(1)\|_\infty\big).
\]
By the triangle inequality and submultiplicativity, the sum of the absolute values of all scaled output entries is at most $C$. If even one coefficient is wrong, the polynomial of scaled differences is a nonzero integer polynomial of degree below $H$ and coefficient mass at most $D'H2^B+C$. It cannot vanish at a primitive complex root, whose minimal polynomial is $X^H+1$.

Take $J'$ with $2^{J'}\ge\max(2,D'H2^B+C)$ and use a fresh prime and root with the preceding size rule for one norm, height parameter $J'$ and prime exceeding $D'$. Compare $D'P(\rho)$ to the evaluation of the integer train, formed using $B_i(0)+\rho^{2^{i-1}}B_i(1)$. Reject if sampling fails. The norm bound shows that a wrong proposal passes with probability at most $1/8$, since the fraction of primes killing the discrepancy is at most $1/8$ and the comparison is exact otherwise. Independent checks accepting only on unanimous agreement decrease false acceptance geometrically. Exhaustion can also reject a correct proposal. This optional check uses additional queries outside Theorem~\ref{R:thm:main}. Reusing a prime on which a proposal was fitted would invalidate the independence assumption.

\section{Scope, and what Lean proves about Part IV}\label{R:sec6}
The two orbit arguments and the distinction between integer and projected minors are essential to the oracle bound. Full train recovery uses exact modular access, a coefficient height bound and an a priori width bound. Estimating approximate values at complex roots is a different input model.

The Lean development first verifies three components. First, the \texttt{DyadicOrbit} lemmas \texttt{ordinary} and \texttt{last\_bit} justify the sampling sets in characteristic zero. Second, the declaration \texttt{RootNorm.}\allowbreak\texttt{protected\_pivots} assumes a specified family of minors with selection, height and prime-pool hypotheses. Third, \texttt{Candidate18.}\allowbreak\texttt{false\_candidate} uses \texttt{RootNorm.fresh}. The candidate must be fixed before the fresh test is drawn. Under the size and sampling hypotheses, the accepting mass for that incorrect candidate is at most one eighth of the reference mass. The bound is pointwise in the candidate. It gives no simultaneous guarantee for a candidate chosen after inspecting the test.

The \texttt{RoundSix} proofs cover the shortened grid, query bound, prefix evaluation, transfer of row relations and majority estimate. The \texttt{RoundSeven} supplement constructs the ordered row bases from the rational rank promise, proves the bound $D_0$, and defines a decoder whose choices depend only on earlier outputs and the supplied samples. The theorem \texttt{complete} proves existence of every required solve and bounded lift, agreement of the pivots, the width bound and every output entry under the two grid independence conditions. The zero case uses empty later index sets, which can be encoded by the width-one zero train.

The theorem \texttt{RoundEight.Shared.recovery} protects a specified independent complex grid. The theorem \texttt{RoundNine.Sampling.recovery} now constructs the grid from the fixed schedule, proves both ranks, and gives the distinct-query bound. Its zero-based depth is the paper's split number minus one. Its coefficient limit is $2^B$ in the present notation. It uses $m(1+2r)$ protected systems, within the stated bound $N$. The theorem covers the empty basis, and includes $m=1$.

For the confidence bound, \texttt{TenPool.precision} strengthens the exceptional fraction to $1/R$ under~\eqref{R:eq:bigpool}. Here is a useful way to reuse the earlier theorem. Let $S$ consist of the eligible primes on which the stated recovery guarantee fails. If $R|S|>|\mathcal P|$, then the density inequality holds for $S$ with constant $RA$. The earlier theorem applied to $S$ would certify all but at most an eighth of $S$, impossible since $S$ is nonempty and every member fails. This argument uses $S$ only as a proof device.

\texttt{TenPool.field\_cap} counts acceptable units with the padded range. \texttt{TenPool.envelope} combines the fixed decoder with the pool bound and the capped failure recurrence. For one-draw prime probability $p_0$ and one-draw probability $z$ of accepting a prime followed by failure, the recurrence is $F_0=1$, $F_{i+1}=(1-p_0)F_i+z$. The formal upper envelope charges one on an exceptional prime and the padded root exhaustion probability otherwise. Its hypotheses include the numerical pool inequalities, the height tests, the progression size, primality and the padding range.

The theorem \texttt{ElevenTrain.both} gives existence of a passing record and correctness of every passing record under the grid conditions. The theorem \texttt{ElevenTrain.precision} carries this conclusion to the finite pool, with the same upper bound on the exceptional fraction as the fixed decoder. The two checks have different purposes. The recovery record tests internal consistency at the sampled points. The independent test above uses fresh samples to challenge a previously fixed proposal.

The analytic density proof, independent bit draws, primality testing, executable implementation and bit-cost estimates retain written arguments or separate tests. The choice-based decoder and the record theorem are mathematical specifications. The code in \texttt{trace15.py} builds and checks records for the rectangular schedule and compares them against direct rational calculations.

\clearpage
\appendix
\part*{Appendices}
\addcontentsline{toc}{part}{Appendices}

\section{Computations}\label{app:checks}
No proof in this paper depends on a computation. The programs listed here test the statements on small cases and check exact identities. They are supplied as ancillary files and are of two kinds.

\lead{Exact scripts of the project} For Part~I they check 550 independent records and the rounding and entropy inequalities. For Part~II they compute 128 residual tables with the cut and product identities up to \(n=42\), exact ternary profiles for 9330 cuts, 420 binary circuits with their product covers, the averaged energy recursion with its lag inequalities, and 27 band distributions. For Part~III they enumerate 59{,}656 local patterns up to \(h=4\). For Part~IV they run the recovery procedure on small inputs in exact arithmetic: 550 successful decodes agreeing with a rational reference computation on 7986 entries, the fixed sampling schedule on 462 splits, 490 accepted recovery records with 504 corrupted records and 63 wrong roots all rejected, and the determinant identities behind the height bound on 84 tensors. All of them were run again for this version and passed.

\lead{Independent checks written for this version} These were written from the statements, without using the project's programs.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \emph{Part~I.} The numerical inequalities of Lemma~\ref{C:lem:cover} were verified for \(64\le n\le6000\): the bound \(2^{15n/16}\) on the number of masks, the bound \(2^{3n/32-6}\) on the number of targets, and the exponent of the probability estimate. The fact that a real span of dimension \(i\) contains at most \(2^i\) Boolean points was tested on 300 random spans.
\item \emph{Part~II.} Residual functions were counted by brute force. The two examples of the text give the stated counts. The inequality~\eqref{W:eq:tag} and the elementary upper bound held on 1500 random cuts, with equality \(w_{\rm sign}=2w_\le\) occurring. At \(n=14\) the logarithms of the widths at a balanced cut differ from the leading terms of Theorem~\ref{W:thm:cut} by at most four bits over the range \(4\le b\le18\); this is a sanity check and not a test of an asymptotic statement.
\item \emph{Part~III.} For \(h=1\) and \(h=2\) the family of Theorem~\ref{X:th:family} was enumerated in full: the midpoint is not attained, all sums are distinct, the sums contain no nonconstant three-term progression, there are exactly two classes on the cube and on the middle layer, and all 13 and 201 fixings of at most \(h\) coordinates pass both local tests with modulus two. Theorem~\ref{X:th:structure} was tested on 300 random instances with restricted domains.
\item \emph{Part~IV.} The \(2\)-adic valuation identity, the generation of the odd residues by \(5\) and \(-1\), and the example modulo \(17\) were verified. The identity~\eqref{R:eq:split} was confirmed numerically at complex roots on 40 random low-rank vectors, the worked example was reproduced, and rational lifting from a single residue with \(p>2D_0^2\) recovered 4000 random fractions. The recovery procedure itself was not reimplemented independently.
\end{itemize}
The theorems of Parts~I and~II are asymptotic and probabilistic and cannot be tested at these sizes. The checks concern the finite identities and small cases only.

\section{Verification status and use of AI tools}\label{app:status}
This section states, for the whole paper, what has been checked and how.

\lead{Written proofs} Every statement is proved in the text or attributed to a cited source. The proofs were developed in many rounds of drafting and adversarial checking. For this consolidated version the four parts were read, the cross-references were rebuilt and the computations of Appendix~\ref{app:checks} were carried out. The results have not been refereed.

\lead{Formal verification} A Lean~4 development accompanies the paper. Its coverage differs between the parts, and the table says what each declaration states.

The development (349 modules, Lean~4.19.0, Mathlib~v4.19.0) was compiled from its sources on 24~December 2026 with warnings treated as errors: 159 modules in this run and 190 in runs made the same day in the same environment for the companion papers, from identical source files. All 349 compiled files are identical, byte for byte, to those recorded by the project. All 349 modules were then replayed in Lean's kernel at trust level zero: 4862 distinct theorems were checked and none skipped. The 236 indexed declarations, which include those in the table, depend on no axioms beyond \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; the sources contain no \texttt{sorry} and no added axioms. The 55 most recent modules were also accepted by \texttt{lean4lean}, an independent implementation of the Lean kernel (627 theorem records). They contain the declarations of the table in the namespaces \texttt{RoundFive}, \texttt{RoundSeven}, \texttt{RoundNine.Sampling}, \texttt{TenPool}, \texttt{TenBox}, \texttt{TenWidth}, \texttt{ElevenBox} and \texttt{ElevenTrain}. The older modules, which contain \texttt{Scope18.paper12}, \texttt{Scope18.paper20}, \texttt{Exchanges}, \texttt{DyadicOrbit} and \texttt{Candidate18}, were not rechecked with it.

\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{0.75cm}p{5.2cm}p{8.6cm}@{}}
\toprule
Part & Lean declaration & What it states\\
\midrule
I & \texttt{Scope18.paper12} & The probability of a width-three encoding with fewer than \(n^{4/3}/(10^6\log n)\) variables tends to zero; likewise below \(n^2/(32768(k+1)(d+1)\log n)\) with at most \(dN\) clauses\\
I & \texttt{RoundFive.guarded} & The guarded-clause equivalence\\
II & \texttt{Scope18.paper20} & Both width estimates at balanced cuts for \(n=4r\) and \(b=3r\), with explicit slack\\
II & \texttt{TenWidth.sandwich}, \texttt{TenWidth.profiles}, \texttt{RoundNine.Windows.profiles} & The inequality~\eqref{W:eq:tag} and the simultaneous width bounds for every bit schedule, including the sign rows\\
II & \texttt{TenBox.cover}, \texttt{ElevenBox.syntactic}, \texttt{ElevenBox.profiles} & The cover by \(3G+1\) products and the finite gate bound for binary decomposable circuits\\
III & \texttt{Exchanges.coarsest}, \texttt{Exchanges.class\_mean}, \texttt{Exchanges.real\_minimum} & Theorem~\ref{X:th:structure}\\
III & \texttt{RoundFive.translated\_ap} & No nontrivial three-term progression, under the stated residue and size assumptions\\
IV & \texttt{DyadicOrbit.ordinary}, \texttt{DyadicOrbit.last\_bit} & The two sampling orbits in characteristic zero\\
IV & \texttt{RoundSeven.complete}, \texttt{RoundNine.Sampling.recovery} & Correct recovery, width and query bound on a protected grid built from the fixed schedule\\
IV & \texttt{TenPool.envelope}, \texttt{ElevenTrain.both}, \texttt{Candidate18.false\_candidate} & The failure bound over the finite pool of primes, the record test, and the test of a fixed candidate\\
\bottomrule
\end{tabular}
\end{center}

\noindent What Lean does \emph{not} cover. In Part~I: the lower bound for widths above three with unlimited clauses, the width accounting and the matching construction. In Part~II: gates of general fan-in, the translations to branching programs and to upper bounds, and the proof through the local limit theorem. In Part~III: the verification that the explicit family has two classes, satisfies the assumptions of the progression lemma and passes the local tests. In Part~IV: the density of primes in progressions, the independence of the random draws, primality testing, the bit-cost estimates and any executable implementation; the Lean theorems are mathematical specifications with explicit hypotheses. A machine-checked statement is only as good as its formulation; the statements are printed in full in the ancillary record \texttt{lean\_statements.txt}. These are machine checks run on one machine. They are not a third-party review.

\lead{Use of AI tools} The author directed the research, chose the questions, requested and reviewed revisions, and takes responsibility for the content. Proof ideas, constructions, program code, exact checks, the Lean development and drafts were produced in interaction with OpenAI ChatGPT and Codex. Anthropic's Claude and Google's Gemini contributed mathematical ideas and checked arguments. Claude was also used to compile and replay the Lean development independently, to write the independent checks of Appendix~\ref{app:checks}, to verify the cited references, and to prepare the exposition of this consolidated version. AI-assisted readings and checks are not independent peer review. Final author review of this version is pending.

\end{document}